\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{balance}
\usepackage{needspace}
\hypersetup{pdftitle={Gibbs stationarity obstructs two-qubit dissipation: exact certificates and interacting families},pdfauthor={Mark Gladden},pdfsubject={C152 / DOT-AX-002 ULTRA C005-01}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\I}{\mathbb I}
\newcommand{\Lind}{\mathcal L}
\newcommand{\Diss}{\mathcal D}
\newcommand{\Vtwo}{\mathcal V_2}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\opnorm}[1]{\norm{#1}_{\mathrm{op}}}
\newcommand{\trnorm}[1]{\norm{#1}_1}
\newcommand{\hsnorm}[1]{\norm{#1}_{2,\mathrm n}}
\newcommand{\pauli}[1]{\mathsf{#1}}
\title{Gibbs stationarity obstructs two-qubit dissipation:\\exact certificates and interacting families}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Certain Gibbs states of two-body Hamiltonians cannot be stationary under any nonzero Lindblad dissipation whose individual jumps act on at most two qubits. We give an explicit six-qubit Hamiltonian and a degree-seven polynomial observable with positive drift for every such jump, including arbitrary complex coefficients and all physical pairs. For every two-body perturbation of operator norm at most $10^{-10}$, an adapted polynomial cancels every Hermitian coherent contribution and certifies $\|\Lind(\rho)\|_1>\Gamma/5000$, where $\Gamma$ is the normalized Hilbert--Schmidt noise rate. The unperturbed cell polynomial also yields interacting examples of arbitrary finite size: an incident coupling budget of $10^{-6}$ gives a positive mean local-output bound proportional to noise per cell. This extension retains target symmetries and allows arbitrary-strength two-body coherent control. Separate exact calibration at nonzero algebraic inverse temperatures gives fully separable high-temperature examples, including a symmetry-breaking six-qubit open family. The proofs combine rational certificates with analytic continuity and local cuts. No detailed balance, uniqueness, or termwise stationarity is assumed; the support restriction is on each jump in an admissible representation, not on a basis for collective jumps.
\end{abstract}
\vspace{0.6em}]
\section{Introduction}\label{sec:intro}
Can noise acting on no more than two qubits at a time leave the Gibbs state of a two-body Hamiltonian stationary? We allow every physical pair, arbitrary complex jump coefficients, and cancellation between dissipators. We also allow a freely chosen coherent Hamiltonian, distinct from the Hamiltonian defining the target. For the explicit states constructed here, these freedoms still do not suffice: every nonzero dissipative contribution in this class moves the state away from stationarity.

\paragraph{Results and mechanism.}
The first result is a six-qubit example with a certified open neighborhood in all 153 one- and two-body Hamiltonian directions. A degree-seven polynomial observable commutes with each perturbed target, hence cancels \emph{every} Hermitian coherent control. Its dissipative drift has one common positive sign for all admissible jumps, so their outputs cannot cancel. The resulting trace-norm residual is bounded below by a fixed fraction of the total noise rate (Theorem~\ref{thm:finite}).

The same polynomial, evaluated on each unperturbed cell, also supplies the local certificate for weakly interacting systems of any finite number of cells. The incident coupling interval is independent of system size. This extension retains exact target symmetries and allows arbitrary-strength \emph{two-body}, not unrestricted many-body, coherent control (Theorem~\ref{thm:cells}). Separate temperature-dependent calibration gives fully separable examples, including a symmetry-breaking six-qubit open family. Table~\ref{tab:scope} separates these conclusions and hypotheses.

The contribution is thus a set of explicit, quantitatively certified counterexamples for the complete pair-support noise class, together with a local-cut extension and high-temperature families. It is not a general obstruction to thermalization or approximate preparation, a claim of minimal support or system size, or a consequence of entanglement alone. Sections~\ref{sec:model}--\ref{sec:temperature} give the model and proofs; the appendices expose the exact finite inputs and normalization.

\begin{table*}[t]
\caption{The four stationarity obstructions at a glance. Here $\Gamma$ is the total normalized noise rate (Section~\ref{sec:model}). Every noise operator is individually supported on at most two qubits, with arbitrary complex coefficients; all pairs are allowed. No row assumes detailed balance or termwise stationarity. The finite proof adapts $p(H)$ to its target; the many-cell proof uses the fixed cell observable $p(h_v)$ and a different coherent-cancellation argument.}\label{tab:scope}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.17\textwidth}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Target and neighborhood & Coherent $G$ & Certified conclusion \\
\midrule
Theorem~\ref{thm:finite} & Six qubits, $\beta=1$, $H=h+V$, $V\in\Vtwo$, $\|V\|_{\mathrm{op}}\le10^{-10}$; no target symmetry required & Any Hermitian matrix, no strength bound & $\|\Lind(\rho_H)\|_1>\Gamma/5000$ for $\Gamma>0$ \\
Theorem~\ref{thm:cells} & $6m$ qubits, $\beta=1$, same-axis intercell bridges, incident budget $s\le10^{-6}$; exact reality and global Pauli symmetry & Any sum of one-/two-qubit terms, no strength bound & Mean cell-output norm $>\Gamma/(5000m)$ for $\Gamma>0$, uniformly in $m$ \\
Corollary~\ref{cor:sep-grid} & Any finite sparse cell grid, $\beta=10^{-4}$, nonzero common bridge interval defined by $C_\beta$ & Any sum of one-/two-qubit terms & Fully separable target; positive drift proportional to $\Gamma/m$ \\
Corollary~\ref{cor:sep-ball} & Six qubits, $\beta=10^{-5}$, a positive-radius ball in all 153 one-/two-body directions & Any sum of one-/two-qubit terms & Fully separable, symmetry-breaking open family; no nonzero pair noise \\
\bottomrule
\end{tabularx}
\end{table*}

\paragraph{Relation to existing methods.}
Local steady-state constraints and positive-coefficient inverse Lindbladian constructions are established methods~\cite{Bairey2020,SouzaIemini}. Guo and coauthors give a broad constructive framework for prescribed stationary states and derive local dynamics for stabilizer Gibbs states~\cite[Secs.~3.1--3.2]{Guo2025}. Their local dressed operators are not restricted to two physical qubits. Likewise, the commuting-Hamiltonian Gibbs samplers of Kastoryano and Brand\~ao use local neighborhoods, not the fixed pair-support class considered here~\cite[Sec.~IV]{Kastoryano2016}. A two-body operator \emph{basis} does not impose our condition: a collective jump built from terms on different pairs generally has larger support.

Tupkary and coauthors formulate thermalization optimization as a semidefinite program under local-conservation constraints~\cite{Tupkary2023}; Sarma and coauthors develop related quantitative limits on Lindblad descriptions~\cite{Sarma2026}. Their weak-coupling and microscopic-consistency questions differ from our exact stationarity question, but the positive-matrix feasibility viewpoint is a close antecedent. We do not claim dual separation itself as new.

The coherent cancellation also has a precise antecedent. Linowski, Rudnicki, and Gneiting characterize coherent stabilizability through the dissipative action within the target's eigenspaces~\cite[Proposition~1 and Eq.~(13)]{Linowski2023}. A polynomial in the target Hamiltonian is a convenient commuting observable; the substantive task here is certifying its strict sign on \emph{every complex pair-jump direction}.

Other no-go theorems answer different questions. Carlen, Huse, and Lebowitz impose ergodic boundary driving and obtain a product-state restriction~\cite[Theorem~1 and Corollary~2]{Carlen2024}. Johnson, Ticozzi, and Viola study frustration-free quasi-local stabilization, including separable obstructions and increasing neighborhoods for noncommuting Ising Gibbs states~\cite[Secs.~5.1 and 5.4.2]{Johnson2016}. Liu and coauthors constrain steady-state degeneracy for certain matrix product density operators without requiring frustration freeness~\cite[Theorem~V.2]{Liu2025}. Here neither uniqueness nor termwise stationarity is required: even nonzero stationary dissipation is excluded in the specified cone.

\section{Support, rates, and dual observables}\label{sec:model}
On $N$ qubits let $H=H^\dagger$ specify the target
\begin{equation}\label{eq:gibbs}
 \rho_{\beta,H}=\frac{e^{-\beta H}}{\Tr e^{-\beta H}}.
\end{equation}
The target Hamiltonian $H$ and the coherent generator Hamiltonian $G$ are different variables. At $\beta=1$ we write $\rho_H$. We study generators that admit a representation
\begin{equation}\label{eq:generator}
\begin{aligned}
 \Lind(X)&=-i[G,X]+\sum_\mu\Diss[J_\mu](X),\\
 \Diss[J](X)&=JXJ^\dagger-\tfrac12\{J^\dagger J,X\}.
\end{aligned}
\end{equation}
Every individual $J_\mu$ is supported on at most two physical qubits. Its coefficients may be complex, its two sites may be arbitrarily far apart, and different jumps may overlap. We state the results for finite families; no bound is placed on their number or finite rates. The required coherent class is specified in each theorem. This is an existence condition on a representation of the generator, not a choice of a privileged Lindblad representation: any generator admitting such a decomposition is covered. Here locality means body order, not a bound on geometric range or on the gates used to implement a channel.

Scalar jump components can be removed. If $J=L+a\I$ with $\Tr L=0$, then
\begin{equation}\label{eq:gauge}
 \Diss[J]=\Diss[L]-i[K,\,\cdot\,],\qquad
 K=\tfrac{i}{2}(\bar aL-aL^\dagger).
\end{equation}
This correction has the same support and belongs to every coherent class used below. Henceforth the jumps are in this traceless gauge. Define
\begin{equation}\label{eq:rate}
 \hsnorm{J}^{2}=2^{-N}\Tr(J^\dagger J),\qquad
 \Gamma=\sum_\mu\hsnorm{J_\mu}^{2}.
\end{equation}
The normalization makes the rate of a fixed local jump independent of spectator qubits. In units with $\hbar=1$, $\Gamma$ has units of inverse time; the energy scale is chosen so that the reference inverse temperature is one. All density-matrix trace norms in this paper are \emph{ordinary}, unnormalized trace norms. In the canonical traceless representation, $\Gamma$ is the trace of the noise coefficient matrix; scalar shifts do not create a nonzero dissipative rate.

For a pair $e$, choose its fifteen nonidentity Pauli words $P_a$ in the order induced by $\pauli{I,X,Y,Z}$ on each site. They are orthonormal for the normalized Hilbert--Schmidt inner product. A traceless pair jump has $J=\sum_a c_aP_a$ and rate $\gamma=\sum_a|c_a|^2$. Given a Hermitian observable $\Omega$, define the Hermitian matrix
\begin{equation}\label{eq:gram}
 (Q_e^{\rho,\Omega})_{ab}
 =\Tr\!\left[\rho\left(P_a\Omega P_b
       -\tfrac12\{P_aP_b,\Omega\}\right)\right].
\end{equation}
Cyclicity of the ordinary trace gives
\begin{equation}\label{eq:pairing}
 \Tr\bigl[\Omega\Diss[J](\rho)\bigr]
       =c^\dagger Q_e^{\rho,\Omega}c.
\end{equation}
In particular the imaginary off-diagonal entries matter. Positivity on real coefficient vectors alone would not suffice.

\par\smallskip\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Dual drift certificate]\label{lem:dual}
Suppose $\Omega=\Omega^\dagger$, $\opnorm{\Omega}\le C$, its pairing with every allowed coherent contribution vanishes, and $Q_e^{\rho,\Omega}\succeq a\I$ for every allowed pair, where $a>0$. Then every generator in the class satisfies
\begin{equation}\label{eq:dual}
 \Tr[\Omega\Lind(\rho)]\ge a\Gamma,\qquad
 \trnorm{\Lind(\rho)}\ge a\Gamma/C.
\end{equation}
\end{lemma}
\begin{proof}
Sum Eq.~\eqref{eq:pairing}, cancel the coherent term, and apply trace duality. A one-site jump can be assigned to any containing pair and is counted only once.
\end{proof}
\end{minipage}\par\smallskip
The key point is that the same observable has the same strict drift sign for all allowed jumps. Their individual outputs need not vanish or point in the same matrix direction. This elementary separation argument is the dual form of the established inverse-Lindbladian feasibility approach~\cite{Tupkary2023,Sarma2026,SouzaIemini}. Strict positivity, rather than a numerical failure to find a generator, is the certificate used here.

The support condition is essential. A single jump $J=\sum_eJ_e$ generally contains cross terms between supports in $\Diss[J]$ and need not be a permitted sum of pair dissipators. For example, the collective jump $J=H$ fixes $\rho_{\beta,H}$, but for our target it acts on more than two qubits. The results do not exclude such generators, ancilla-assisted enlarged systems, non-Markovian dynamics, or time-dependent preparation protocols outside Eq.~\eqref{eq:generator}.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/support_contract.pdf}
\caption{The support contract for the six-qubit result. The reference Hamiltonian has eleven Pauli terms on the five edges of a path. Noise may act on any of the fifteen physical pairs, including the highlighted end-to-end pair, with arbitrary complex coefficients in each local operator algebra. The circular layout below only displays the allowed-pair set. The coherent matrix in Theorem~\ref{thm:finite} may be any Hermitian matrix.}
\label{fig:support}
\end{figure}

\section{A robust six-qubit obstruction}\label{sec:finite}
Number sites $0,\ldots,5$, from left to right in a Pauli word, and use the standard Hermitian Pauli matrix $Y$. The reference Hamiltonian is
\begin{equation}\label{eq:h}
\begin{aligned}
 h={}&\pauli{ZZIIII}+\pauli{YYIIII}
       +\pauli{IYYIII}+\pauli{IXXIII}\\
    &+\pauli{IIIZZI}+\pauli{IIIYYI}
       +\pauli{IIIIYY}+\pauli{IIIIXX}\\
    &+\pauli{IIXXII}+\pauli{IIYYII}+\pauli{IIZZII}.
\end{aligned}
\end{equation}
Its interaction graph is a connected path and $\opnorm h\le11$. It is a concrete certifiable example, not a proposed generic model or a claim that six qubits are necessary. Let $\Vtwo$ be the real span of all Hermitian Pauli words of weights one and two on these sites. It has dimension $18+15\cdot9=153$ and includes non-nearest-neighbor couplings and odd-$Y$ terms.

\par\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Six qubits; arbitrary coherent control]\label{thm:finite}
Let $H=h+V$, where $V\in\Vtwo$ and $\opnorm V\le10^{-10}$. At inverse temperature one, every generator~\eqref{eq:generator} with individually one- or two-qubit jumps and \emph{any} Hermitian $64\times64$ matrix $G$ satisfies
\begin{equation}\label{eq:finite}
 \Tr[p(H)\Lind(\rho_H)]\ge\tfrac9{10}\Gamma,
 \qquad \opnorm{p(H)}<4001,
\end{equation}
where $p$ is the polynomial below. The drift inequality is strict for $\Gamma>0$, and then
\begin{equation}\label{eq:finite-norm}
 \trnorm{\Lind(\rho_H)}>\Gamma/5000.
\end{equation}
Thus no generator in this class with nonzero dissipation has $\rho_H$ as a stationary state.
\end{theorem}
\end{minipage}\par\smallskip
There is no control-strength bound, detailed-balance assumption, requirement that individual terms be stationary, or spectral nondegeneracy assumption. Target symmetries are not required in this neighborhood. For example,
\begin{equation}\label{eq:broken}
 H_* = h+\frac{\pauli{ZIIIII}+\pauli{IYIIII}+\pauli{XIIYII}}{3\cdot10^{10}}
\end{equation}
belongs to it, breaks the reference global Pauli symmetries and reality condition, and remains connected. The $\pauli{XIIYII}$ term adds an edge between sites 0 and 3; the original path is retained as a subgraph.

\subsection{The polynomial observable}
Write $T_0(x)=1$, $T_1(x)=x$, and $T_{k+2}(x)=2xT_{k+1}(x)-T_k(x)$. Set
\begin{equation}\label{eq:polynomial}
 p(H)=\sum_{k=0}^{7}c_k T_k(H/8),
\end{equation}
with the eight integer coefficients
\begin{equation}\label{eq:c}
 (c_0,\ldots,c_7)=
 \begin{gathered}[t]
 (10824,24787,20414,16448,\\
  13327,9763,5177,1467).
 \end{gathered}
\end{equation}
Since $p(H)$ commutes with $\rho_H$, cyclicity gives
\begin{equation}\label{eq:coherent-all}
 \Tr\bigl(p(H)[-iG,\rho_H]\bigr)=0
 \quad\text{for every }G=G^\dagger.
\end{equation}
This is the commuting-observable criterion of Ref.~\cite{Linowski2023}, now with an explicit polynomial that has the needed dissipative sign. The observable is a dual test, not a proposed local jump or a claim of easy measurement.

The sign has a useful spectral interpretation. In an energy eigenbasis, write $r_j=e^{-E_j}/\sum_k e^{-E_k}$ and $w_i=p(E_i)$. Then
\begin{equation}\label{eq:spectral-drift}
 \Tr[p(H)\Diss[J](\rho_H)]
 =\sum_{i,j}r_j|J_{ij}|^2(w_i-w_j).
\end{equation}
Coherent evolution cannot change these weighted populations to first order. Individual summands need not be positive: the pair-support restriction links the transition amplitudes, and positivity of the full pair Gram matrices certifies their positive total. This is why a commuting observable alone would not prove the obstruction.

\subsection{Finite positivity and analytic transfer}
The exact certificate in Appendix~\ref{app:polynomial} establishes
\begin{equation}\label{eq:base-poly}
\begin{gathered}
 \opnorm{p(h)}<4000,\qquad Q_e^{\rho_h,p(h)}\succ(1-\eta)\I,\\
 e\subset\{0,\ldots,5\},\quad |e|=2,
\end{gathered}
\end{equation}
where $0<\eta<10^{-3}$ is an explicit rational error allowance. The calculation first uses a normalized degree-40 Taylor polynomial for $e^{-h}$; sixty rational blocks of sizes $3,4,4,4$ have 225 positive leading principal minors after subtracting the identity. The full complex matrices, rather than only their real parts, are reconstructed. Four physical symmetry sectors provide a separate exact norm bound. These are finite integer and rational checks, not floating-point eigenvalue tolerances.

Here is the complete perturbative implication. Writing $p(x)=\sum_{k=0}^7a_kx^k$, telescoping matrix powers at $\opnorm H,\opnorm h<12$ gives
\begin{equation}\label{eq:poly-lipschitz}
\begin{aligned}
 \opnorm{p(H)-p(h)}&\le L_p\epsilon,\\
 L_p=\sum_{k=1}^7k|a_k|12^{k-1}&=\frac{17570043}{8},
\end{aligned}
\end{equation}
where $\epsilon=\opnorm V$. No commutation between $h$ and $V$ is used.

For $\rho_t=\rho_{h+tV}$, differentiation of the normalized exponential yields
\begin{equation}\label{eq:duhamel}
 \dot\rho_t=-\int_0^1\rho_t^{1-u}V\rho_t^u\,du
                  +\rho_t\Tr(\rho_t V).
\end{equation}
Both terms have operator norm at most $\epsilon$. In dimension 64 this gives the deliberately conservative bound
\begin{equation}\label{eq:gibbs128}
 \trnorm{\rho_H-\rho_h}\le128\epsilon.
\end{equation}
For $J=\sum_{a=1}^{15}c_aP_a$ and $\gamma=\sum|c_a|^2$, Cauchy--Schwarz implies $\opnorm J^2\le15\gamma$ and
$\trnorm{\Diss[J](X)}\le30\gamma\trnorm X$.
Move the state in the pairing with $p(h)$, and move the observable in the pairing with $\rho_H$. Equations~\eqref{eq:base-poly}--\eqref{eq:gibbs128} give
\begin{equation}\label{eq:finite-loss}
\begin{split}
 \Tr[p(H)\Diss[J](\rho_H)]
  &>b(\epsilon)\gamma\quad (J\ne0),\\
 b(\epsilon)&=1-\eta-30(L_p+512000)\epsilon.
\end{split}
\end{equation}
Exact rational comparison gives $b(10^{-10})>0.9911>9/10$ and $4000+L_p10^{-10}<4001$. Sum over jumps, use Eq.~\eqref{eq:coherent-all}, and note $(9/10)/4001>1/5000$. This proves Theorem~\ref{thm:finite}.

The small radius is a proved neighborhood, not a claim of practical tolerance or an optimal radius. The theorem is stated only for the supplied two-body perturbation class. No degree-minimality claim is made for $p$.

\section{Interacting systems with a common coupling interval}\label{sec:cells}
The polynomial certificate can be reused on each cell. Set $W=p(h)$ and $\tau=\rho_h$. Since $h$ is real and invariant under global $X$ and $Z$ conjugations, its real polynomial $W$ has the same properties. Equation~\eqref{eq:base-poly} and $\eta<10^{-3}$ give
\begin{equation}\label{eq:W}
 \opnorm W<4000,\qquad Q_e^{\tau,W}\succ\tfrac{999}{1000}\I,
 \qquad \tau=\rho_h,
\end{equation}
for all fifteen internal pairs. These are precisely the inputs to the size-uniform argument. The use of the same polynomial does not identify $\sum_v p(h_v)$ with $p(H_m)$, or imply that the cell sum commutes with the interacting target. The coherent cancellation below is a different, symmetry-based argument; it does not extend the coherent class to arbitrary many-body control.

Take $m\ge1$ cells and write
\begin{equation}\label{eq:linked}
 H_m=\sum_{v=1}^{m}h_v+\sum_e B_e.
\end{equation}
Each physical bridge joins one qubit in each of two different cells and has the form
\begin{equation}\label{eq:bridge}
 B_e=x_eX_iX_j+y_eY_iY_j+z_eZ_iZ_j,
 \qquad x_e,y_e,z_e\in\R.
\end{equation}
Parallel bridges, repeated ports, cycles, zero couplings, and disconnected cell graphs are allowed. Define the incident budget, counting bridges with multiplicity,
\begin{equation}\label{eq:s}
 s_v=\sum_{e:\,v\in e}\opnorm{B_e},\qquad s=\max_v s_v.
\end{equation}
The full Gibbs state at inverse temperature one is $\rho_m=\rho_{H_m}$. The coherent $G$ may be any sum of one- and two-qubit Hermitian terms, of arbitrary strength and on arbitrary pairs. Its terms and the jumps need not have the target's symmetries.

\begin{theorem}[Uniform local-density obstruction]\label{thm:cells}
For Eq.~\eqref{eq:linked}, let
\begin{equation}\label{eq:Am}
 A_m=\frac1{4000m}\sum_{v=1}^{m}W_v,
 \qquad \opnorm{A_m}<1.
\end{equation}
Every generator in the preceding class satisfies
\begin{equation}\label{eq:density}
 \Tr[A_m\Lind(\rho_m)]
 \ge\left(\frac{999}{4000000}-32s\right)\frac{\Gamma}{m}
\end{equation}
and
\begin{equation}\label{eq:local-output}
 \frac1m\sum_{v=1}^{m}
 \trnorm{\Tr_{v^c}\Lind(\rho_m)}
 \ge\left(\frac{999}{4000000}-32s\right)\frac{\Gamma}{m}.
\end{equation}
If $s\le10^{-6}$, the coefficient is at least
$871/4000000>1/5000$. Thus $\Gamma>0$ excludes exact stationarity at every finite $m$, with a common coupling interval.
\end{theorem}
For example, a connected cell chain or a finite square grid with at most four incident physical bridges per cell satisfies the hypothesis whenever each bridge has norm at most $1/4000000$. The result permits bath pairs between cells that have no Hamiltonian bridge. It is not just a nearest-neighbor noise obstruction.

\subsection{Why coherent strength does not enter}
Both $H_m$ and $\rho_m$ are real and invariant under the two global Pauli conjugations. The same is true of each $W_v$. In a trace pairing with $W_v$ and $\rho_m$, one may therefore twirl $G$ by those conjugations. Among one- and two-qubit Pauli terms, the only nonconstant survivors are same-axis pairs $XX$, $YY$, and $ZZ$. Each survivor is real symmetric. Its commutator with the real symmetric $\rho_m$ is real antisymmetric, so
\begin{equation}\label{eq:twirl}
 \Tr[W_v(-i[G,\rho_m])]=0
\end{equation}
for every allowed $G$. This is exact cancellation at the \emph{interacting} target, not a continuity estimate multiplied by an unbounded coherent strength.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/cell_cut.pdf}
\caption{The local cut behind Theorem~\ref{thm:cells}. Solid bridges incident to cell $v$ are deleted only to define a comparison Gibbs state; the original generator is not changed. A crossing jump (dashed) is retained in its entirety, including interference between its Pauli components. The exterior may remain correlated, but its port marginal is $\I/2$. Each jump is charged to at most two cells, so the error depends on $s_v$, not on the volume. The drawing illustrates one cut and does not restrict the allowed graph or bath pairs.}\label{fig:cut}
\end{figure}

\subsection{Local cuts and complete crossing jumps}
Delete the bridges incident to cell $v$. The cut Gibbs state factors as
$\rho^{(v)}=\tau_v\otimes\rho_{v^c}^{(v)}$. Every exterior one-qubit marginal is $\I/2$ by the retained global Pauli symmetries. The dimension-independent version of Eq.~\eqref{eq:duhamel}, using Schatten H\"older rather than an operator-to-trace conversion, gives
\begin{equation}\label{eq:cut}
 \trnorm{\rho_m-\rho^{(v)}}\le2s_v.
\end{equation}
This bound depends on incident interactions, not the total energy or number of cells.

A jump crossing from cell $v$ to cell $u$ can be written
$J=\sum_{a,b=0}^3j_{ab}\sigma_a\otimes\sigma_b$, with $j_{00}=0$ and $\sigma_0=\I$. At the cut for $v$, partial trace reduces its \emph{entire} dissipator to the jumps $K_b=\sum_a j_{ab}\sigma_a$ on the cell port. Scalar parts of $K_b$ are moved into the coherent term by Eq.~\eqref{eq:gauge}. No cross terms within a jump are discarded. The rates charged to the two endpoints are
\begin{equation}\label{eq:allocation}
 \alpha_v=\sum_{a\ne0,b}|j_{ab}|^2,\qquad
 \alpha_u=\sum_{a,b\ne0}|j_{ab}|^2.
\end{equation}
Their sum is at least $\gamma=\sum_{a,b}|j_{ab}|^2$. An internal jump is charged once. Applying Eq.~\eqref{eq:W} at these cuts therefore gives a total calibration greater than $(999/1000)\Gamma$ before the cut errors.

A pair jump obeys the sharper local-dimension estimate $\opnorm J^2\le4\gamma$ and hence
$\trnorm{\Diss[J](X)}\le8\gamma\trnorm X$.
It touches at most two cells. Equations~\eqref{eq:cut} and~\eqref{eq:W} bound the total error in $\sum_v\Tr[W_v\Lind(\rho_m)]$ by
$4000\cdot32s\Gamma$.
Divide by $4000m$ and use Eq.~\eqref{eq:twirl} to obtain Eq.~\eqref{eq:density}. Trace duality applied separately on each cell yields Eq.~\eqref{eq:local-output}. Appendix~\ref{app:cell} details the witness reuse and the crossing identity.

\section{Temperature calibration and separable examples}\label{sec:temperature}
Does the obstruction require entanglement? The following applications show that it does not. The preceding $\beta=1$ constants do not establish separability. A separate exact rank certificate supplies the temperature-dependent witnesses needed for high-temperature examples. Neither $4000$ nor the polynomial coefficients are transferred unchanged to high temperature.

\begin{proposition}[Exact pair calibration]\label{prop:calibration}
For every nonzero real algebraic $\beta$, there is a Hermitian observable $O_\beta$, real and invariant under global $X$ and $Z$ conjugations, such that
\begin{equation}\label{eq:calibration}
 Q_e^{\rho_{\beta,h},O_\beta}=\I_{15}
 \quad\text{for every pair }e.
\end{equation}
An explicit finite constant is
\begin{equation}\label{eq:Cbeta}
 C_\beta=1+\sum_P|w_P(\beta)|,
 \qquad O_\beta=\sum_Pw_P(\beta)P,
\end{equation}
where the coefficients are obtained from the fixed square system in Appendix~\ref{app:temperature}. In particular $\opnorm{O_\beta}<C_\beta$.
\end{proposition}
The system contains 468 independent real noise coordinates and 543 available observable coordinates. A selected $468\times468$ minor is certified invertible at $\beta=1$. Its determinant is an exponential polynomial with algebraic coefficients and exponents. After grouping equal exponents, the Lindemann--Weierstrass theorem makes it nonzero at every nonzero real algebraic $\beta$. Analyticity also gives calibration for real $\beta$ outside a discrete exceptional set; no claim is made that every nonzero real temperature is covered.

The local-cut proof now uses $O_\beta$ and
$\trnorm{\rho_{\beta,H_m}-\rho_{\beta,H_m^{(v)}}}\le2|\beta|s_v$.
Consequently
\begin{equation}\label{eq:beta-density}
 \Tr\!\left[\frac{\sum_v O_{\beta,v}}{mC_\beta}
                  \Lind(\rho_{\beta,H_m})\right]
 \ge\left(\frac1{C_\beta}-32|\beta|s\right)\frac{\Gamma}{m}.
\end{equation}
The same lower bound holds for the mean cell-output norm. In particular, $s\le1/(64|\beta|C_\beta)$ leaves at least $\Gamma/(2mC_\beta)$.

\begin{corollary}[Fully separable interacting grids]\label{cor:sep-grid}
Place the cells on any finite rectangular square grid. For each rightward or upward cell edge use an $XX$ bridge from qubit 5 of its source cell to qubit 0 of its destination. Let $\beta=10^{-4}$ and
\begin{equation}\label{eq:sep-box}
 |x_e|<\min\{1,(256\beta C_\beta)^{-1}\}.
\end{equation}
Every Gibbs state in this common open box is fully separable, and every generator allowed in Theorem~\ref{thm:cells} with $\Gamma>0$ has nonzero output at that state. Taking all bridge coefficients positive gives connected examples at every finite grid size.
\end{corollary}
\begin{proof}
There are at most four bridges incident to a cell, so Eq.~\eqref{eq:beta-density} is strictly positive under Eq.~\eqref{eq:sep-box}. In the specified Pauli-term decomposition of $H_m$, each term has norm at most one and support at most two, and the maximum degree of the \emph{term-overlap graph} is at most six. Bakshi, Liu, Moitra, and Tang prove full separability at $\beta<1/(100dK)$ for $K$-local Pauli terms of unit norm and overlap degree $d$~\cite[Definitions~1.3--1.4 and Theorem~1.5]{Bakshi2025}. Here $K=2$, $d\le6$, and $10^{-4}<1/1200$.
\end{proof}
This is an application of their separability theorem. The common interval is defined by a finite $C_\beta$ but has not been reduced to a useful decimal width.

The symmetry restriction can also be removed for a \emph{single} high-temperature cell, using a different adapted-observable argument rather than the fixed polynomial. Put $b=|\beta|$ and
\begin{equation}\label{eq:rbeta}
\begin{aligned}
 a_\beta&=\frac{b e^{-22b}}3,\\
 r_\beta&=\min\left\{\frac12,
 \frac{a_\beta}{131072C_\beta b},
 \frac1{64C_\beta b}\right\}>0.
\end{aligned}
\end{equation}
The exact commutator-conditioning certificate described in Appendix~\ref{app:temperature} permits orthogonal projection of $O_\beta$ onto the annihilator of the perturbed two-body coherent image. For $\opnorm V\le r_\beta$, the resulting observable has norm below $C_\beta+1$ and pairs with $\Lind(\rho_{\beta,h+V})$ by at least $\Gamma/2$. This argument allows unlimited \emph{two-body} control, not arbitrary many-body control.

\begin{corollary}[A separable symmetry-breaking open family]\label{cor:sep-ball}
At $\beta=10^{-5}$, every $V\in\Vtwo$ with $\opnorm V<r_\beta$ gives a fully separable six-qubit Gibbs target that is not stationary under any generator with $\Gamma>0$, individually two-qubit jumps, and arbitrary-strength two-body coherent control.
\end{corollary}
\begin{proof}
The drift assertion follows from the preceding adapted-observable bound. Each of the 153 Pauli coefficients of $h+V$ has magnitude below two. Thus $(h+V)/2$ has unit-norm terms, $K=2$, and term-overlap degree at most 86. The effective inverse temperature is $2\beta=1/50000<1/17200$, so the same theorem of Bakshi and coauthors applies. The full 153-dimensional open ball includes perturbations breaking all the reference symmetries.
\end{proof}
The radius in this corollary is positive and explicitly defined, but is not the numerical radius of Theorem~\ref{thm:finite}. The high-temperature statement does not inherit that theorem's unrestricted coherent class.

\section{Interpretation and limitations}\label{sec:discussion}
The obstruction is to stationarity itself, not merely to rapid mixing or uniqueness. A positive common sign in a dual observable prevents cancellation among all allowed dissipators, even though their outputs need not separately vanish. This is stronger than a failure of a particular bath design. Nevertheless, it is a result about specific Gibbs targets and an explicitly restricted noise cone, not about all local quantum thermalization.

The finite and extended results answer different questions. The adapted polynomial $p(H)$ withstands symmetry breaking and arbitrary many-body coherent control on six qubits. The fixed-cell sum $\sum_v p(h_v)$ in the common all-size coupling interval instead uses exact target reality and global Pauli symmetry, with a coherent Hamiltonian restricted to body order two. It does not prove a symmetry-breaking open phase at arbitrarily large size under unlimited control, and it does not exclude three-qubit or collective jumps. No positive, strictly pair-supported sampler for these obstructed targets is implied by a positive construction for another Hamiltonian family.

The normalization by cells is material. For independent cells with a fixed full-rank target $\tau$ and local trace-zero output $X$, the product-state construction can have global output trace norm at most
\begin{equation}\label{eq:normalization-limit}
 \sqrt{m\,\Tr(X\tau^{-1}X)}
\end{equation}
while its total noise rate is proportional to $m$. Thus a size-independent lower bound proportional to \emph{total} noise cannot be inferred from the local-density theorem. Appendix~\ref{app:cell} gives the short comparison. Likewise, a residual at the target is not automatically a state-distance floor or a finite-time experimental signal: such conversions require an appropriate bound on generator activity, including relevant coherent terms. The small certified radii are not presented as experimentally accessible tolerances.

The separable examples locate the restriction elsewhere than entanglement. Full separability is compatible with nontrivial correlations and does not ensure realization by a prescribed Markovian noise cone. Efficient preparation results for separable high-temperature Gibbs states~\cite{Bakshi2025} therefore do not contradict these stationarity obstructions.

Known exact Gibbs samplers also use a different support model. Chen, Kastoryano, and Gily\'en construct exact noncommutative Gibbs samplers with quasi-local structure~\cite{Chen2025}; Ding, Li, and Lin explicitly prove quasi-locality of both their jump and coherent operators~\cite[Proposition~20]{Ding2024}. The recent all-to-all construction of Bertoni and De Palma uses an actual jump $\rho^{1/4}P\rho^{-1/4}$, not the single-site proposal $P$ itself~\cite[Definition~3.5]{Bertoni2026}. The thermally dressed jump generally has larger support. Bergamaschi's stationarity test probes local observables under a specified detailed-balanced Gibbs sampler~\cite[Definition~3.1]{Bergamaschi2026}; our quantifier is instead over every generator in the strict pair cone. Ma, Khemani, and Sang similarly distinguish strictly local from quasi-local dynamics in their circuit-based treatment of finite-temperature phases~\cite[Sec.~V, footnote~3]{Ma2026}. These are compatible notions of locality, not competing answers to an identical question.

The most direct next questions are whether a larger neighborhood can be certified for the same target, whether another compact observable can extend the many-cell coherent class, and which larger support is sufficient for exact stationary dissipation. The present certificates do not determine a minimal sufficient support, an optimal polynomial degree, or a practical high-temperature coupling width. Positive constructions for other Hamiltonian families and larger jump supports remain compatible with these obstructions.

\section{Computation and verification}\label{sec:verification}
The proofs use written analytic arguments, exact finite computations, and accepted but partial Lean declarations. Numerical searches supplied candidate observables and inverse matrices; integer or rational acceptance tests certify the finite inequalities. Appendix~\ref{app:repro} describes the independent replay routes and their inputs.

The final accepted extension proves the genuine Euclidean operator norm of the actual $64\times64$ physical polynomial witness is at most $3999<4000$. Its complete route joins the literal polynomial/Horner identity, actual physical words and sector actions, all four sector certificates, complete frame and scaled transport. The conclusion has no extra assumed norm, basis, table-equality or symmetry premise. This 41-module cold run contains six copied dependencies and 35 new modules; it does not formalize an entire stationarity theorem.

Earlier accepted DRE13 sources separately prove the normalized physical Gibbs derivative and continuity, including \texttt{hasDerivAt\_gibbs\_affine} and \texttt{norm\_gibbs\_sub\_le}. The 41-module run covers the polynomial norm. The older Gram certificate applies to the dyadic witness, while the current drift argument uses the polynomial and its Taylor-state Gram.

New-source arbitrary-complex pair-Gram positivity, thermal approximation/transfer and drift application, perturbative assembly and the full finite-cell theorem remain outside the current formal endpoint. The many-cell, algebraic-temperature and separability applications are also not wholly kernel-checked. These are formal-coverage boundaries, not missing written arguments. The polynomial-to-cell reuse is an analytic deduction with unchanged theorem assumptions and constants.

The final zero-reuse cold passed all 41 Lean executions, 227 standard-only axiom prints and 246 stable source pins, with preserved source/object pairs and fresh independent joined and terminal acceptance. Earlier acceptance histories remain separate. No Lean compilation was performed during publication assembly, and no further proof work is promised. The source/evidence companion pins configuration and dependencies without claiming a portable clean-machine formal release. Exact-computation receipts support finite checks rather than theorem-coverage percentages.

\section{Research method and contributions}\label{sec:contributions}
This work was developed within the AbPh research workflow through EQP AI, an independent research laboratory, under Mark Gladden's research direction. Gladden commissioned and supervised the research, its critical examination, and this publication preparation. The author is responsible for the final selection and approval of the scientific claims and disclosures. Detailed prototype-engineering contributions, individual model assignments, and aggregate resource totals are not reconstructed from incomplete records.

AI systems contributed substantively to mathematical ideation, derivations, proof drafts, numerical proposals, exact-arithmetic code, literature comparison, internal criticism, scoped formalization, and manuscript writing. The supplied record contains repeated development, critic, blind-review, and formal-checking passes. These were internal AI-assisted controls, not external human peer review. This paper reports the retained scientific results rather than treating the workflow or the number of reviews as evidence that the results are correct. No experiment measuring the effectiveness of the AI workflow is claimed.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited at the points where their methods and results enter, especially the work on inverse Lindbladian reconstruction, thermalization semidefinite programs, coherent stabilizability, quasi-local stabilization, and high-temperature separability. Citation implies neither participation in this project nor endorsement. The Lean and mathlib communities provide the formal infrastructure used in the supplied verification work~\cite{Lean4,Mathlib}.

The accompanying materials contain the editable manuscript, exact scientific inputs and consumers, replay receipts, a claim-to-source map, and scoped verification evidence. Source versions and reading scope for comparison papers are indexed with original URLs. The evidence identifies accepted proof sources separately from conditional or uncompiled continuations. No public archival identifier is assigned in this manuscript version.

\clearpage\onecolumn
\appendix
\numberwithin{equation}{section}
\renewcommand{\theequation}{\thesection\arabic{equation}}
\section{The polynomial certificate from physical Pauli matrices}\label{app:polynomial}
This appendix specifies the finite calculation behind Eq.~\eqref{eq:base-poly}. All tensor products use the leftmost site as the most significant bit. For a Pauli word $w$, let $x(w)$ mark its $X$ or $Y$ positions, $z(w)$ its $Z$ or $Y$ positions, and $n_Y(w)$ its \emph{actual} number of $Y$ letters. Then
\begin{equation}\label{eq:pauli-action}
 P_w e_b=i^{n_Y(w)}(-1)^{\operatorname{popcount}(z(w)\mathbin{\&}b)}e_{b\mathbin{\oplus}x(w)}.
\end{equation}
In particular the phase of a two-$Y$ word is not obtained by dropping the even $Y$ count. This convention fixes every integer, sign, and imaginary Gram entry below.

\subsection{A polynomial identity before any norm estimate}
Multiplication of Eq.~\eqref{eq:polynomial} by $d=32768$ gives the integer polynomial
\begin{equation}\label{eq:Qpoly}
\begin{split}
 Q(X)=d\,p(X)={}&-47185920\I+57298944X+14027776X^2-3028224X^3\\
 &-1135040X^4-8096X^5+20708X^6+1467X^7.
\end{split}
\end{equation}
There is no assumption $\opnorm{H/8}\le1$; the Chebyshev notation is simply a polynomial representation. To check the conversion without a spectral argument, define $S_0(X)=\I$, $S_1(X)=X$, and
$S_{k+2}(X)=2XS_{k+1}(X)-64S_k(X)$. Direct recurrence in the integer polynomial ring gives
\begin{equation}\label{eq:scaled-poly}
 \sum_{k=0}^7c_k8^{7-k}S_k(X)=64Q(X).
\end{equation}
The identity holds in any unital ring under evaluation at one element, with integer coefficients central. Over $\C$, $S_k(X)=8^kT_k(X/8)$ and $8^7=64d$, so Eq.~\eqref{eq:Qpoly} is exactly the observable in the theorem. This join avoids identifying an unrelated literal sector matrix with the physical Hamiltonian.

\subsection{The four physical sectors}
For $p,t\in\{0,1\}$ and four-bit $u=(u_1,u_2,u_3,u_4)$, put
\begin{equation}\label{eq:frame}
 r_p(u)=(0,u_1,u_2,u_3,u_4,p\oplus u_1\oplus u_2\oplus u_3\oplus u_4),
 \qquad S_{pt}e_u=e_{r_p(u)}+(-1)^t e_{\overline{r_p(u)}}.
\end{equation}
The bar complements all six bits. These $64\times16$ matrices obey
\begin{equation}\label{eq:frame-identities}
 S_{pt}^\dagger S_{p't'}=2\delta_{pp'}\delta_{tt'}\I_{16},
 \qquad \sum_{p,t}S_{pt}S_{pt}^\dagger=2\I_{64}.
\end{equation}
Thus $S_{pt}/\sqrt2$ are mutually orthogonal isometries with complete range. The $Z^{\otimes6}$ and $X^{\otimes6}$ eigenvalues are respectively $(-1)^p$ and $(-1)^t$.

Literal application of Eq.~\eqref{eq:pauli-action} to each Hamiltonian term gives $hS_{pt}=S_{pt}H_{pt}$, where
\begin{equation}\label{eq:Hsector}
\begin{split}
 H_{pt}={}&\pauli{ZIII}+\pauli{YYII}+\pauli{XXII}+\pauli{IIZZ}
       +\pauli{IIYY}+\pauli{IIIX}+\pauli{IXXI}+\pauli{IYYI}+\pauli{IZZI}\\
 &-(-1)^t\pauli{ZXXX}-(-1)^p\pauli{ZZZX}.
\end{split}
\end{equation}
For audit, the ordered images of the eleven terms of Eq.~\eqref{eq:h} are
\begin{equation}\label{eq:term-map}
\begin{gathered}
 \pauli{ZIII},\ -(-1)^t\pauli{ZXXX},\ \pauli{YYII},\ \pauli{XXII},\
 \pauli{IIZZ},\ \pauli{IIYY},\ -(-1)^p\pauli{ZZZX},\ \pauli{IIIX},\
 \pauli{IXXI},\ \pauli{IYYI},\ \pauli{IZZI}.
\end{gathered}
\end{equation}
Symmetry reduction of positive matrices is an established method~\cite{Gatermann2004}. The purpose of this explicit construction is to bind the reduced matrices to these particular physical Pauli words and preserve the factors of two in the frame.

\subsection{A rational operator-norm certificate}
Set $B_{pt}=Q(H_{pt})$. Integer Horner evaluation followed by two squarings yields the maximum absolute row sums of $B_{pt}^4$ in Table~\ref{tab:rowcaps}. They are all less than $(4000d)^4=295147905179352825856000000000000$. In fact, with $K=3999d=131039232$, the largest row sum $M$ satisfies
\begin{equation}\label{eq:strictcap}
 K^4-M=101956592754160457090939513543015>0.
\end{equation}
Since $B_{pt}^4$ is Hermitian, the absolute column and row norm bounds coincide. The Schur norm bound gives $\opnorm{B_{pt}^4}\le K^4$, and Hermitian functional calculus gives $\opnorm{B_{pt}}\le K$. The complete orthogonal frame in Eq.~\eqref{eq:frame-identities} then gives
\begin{equation}\label{eq:physicalnorm}
 \opnorm{p(h)}=d^{-1}\max_{p,t}\opnorm{B_{pt}}\le3999<4000.
\end{equation}
There is no extra factor $2$, $16$, or $64$ in this compression. We retain the conservative bound $4000$ in the theorem and perturbation estimates.

\begin{table}[h]
\centering\small
\caption{Exact sector row bounds for the physical polynomial. The sector order is $(Z^{\otimes6},X^{\otimes6})$; row labels are zero based.}\label{tab:rowcaps}
\begin{tabular}{@{}crr@{}}\toprule
Sector & Maximum absolute row sum of $B_{pt}^4$ & Attaining row\\\midrule
$(+,+)$ & $192896275182031867044309237687961$ & 7\\
$(+,-)$ & $175730942878257944849487672893577$ & 0\\
$(-,+)$ & $189226470346476833646411801167217$ & 7\\
$(-,-)$ & $164015968325711612675448501378289$ & 8\\\bottomrule
\end{tabular}
\end{table}

\subsection{Thermal normalization and full complex Gram positivity}
Let
\begin{equation}\label{eq:taylor40}
 T=\sum_{k=0}^{40}\frac{(-h)^k}{k!},\qquad
 z_0=\frac{\Tr T}{64}
 =\frac{300879965659989859882735775317502753732253475471}
 {4662373047130844196260635826263519395840000000},\qquad
 \rho_0=\frac{T}{64z_0}.
\end{equation}
The tail estimate
\begin{equation}\label{eq:tail40}
 t=\frac{11^{41}}{41!(1-11/42)},\qquad
 \opnorm{e^{-h}-T}\le t,\qquad
 e_\rho=\frac{2t}{z_0-t}
\end{equation}
has a strictly positive denominator. Comparing the two normalized operators gives
$\trnorm{\rho_h-\rho_0}\le2t/z_0\le e_\rho$. This argument uses an operator remainder and the partition error; it does not require $T$ to be positive.

Reconstruct Eq.~\eqref{eq:gram} with $\rho_0$ and $p(h)$ by literal products. Each pair basis splits according to the two global Pauli characters into blocks of sizes $3,4,4,4$. If
$D_{aa}=i^{n_Y(P_a)}$, then $D^\dagger Q_e^{\rho_0,p(h)}D$ is real symmetric within these blocks and zero between them. The phase transformation is unitary and retains the complex coefficient cone. The exact certificate verifies every leading principal minor of every block after subtracting the identity is positive. Sylvester's criterion gives
\begin{equation}\label{eq:Q0}
 Q_e^{\rho_0,p(h)}\succ\I_{15}\quad\text{for all fifteen pairs}.
\end{equation}
There are 60 blocks and 225 minors. The reconstruction covers all 3375 Gram entries, including 360 nonzero imaginary positions and 2520 between-character zeros. An equivalent nine-pair transport core is supplied, but the replay checks all fifteen physical pairs directly.

For a pair jump of rate $\gamma$, the $30\gamma$ dissipator bound and Eq.~\eqref{eq:physicalnorm} show that the thermal transfer loses at most $120000e_\rho\gamma$. Explicitly,
\begin{equation}\label{eq:eta}
 \eta=120000e_\rho
 =\frac{7169066081999070766052873995927672201789071840000}
 {9560460878975069122777801068826675016810386675636559}
 <10^{-3}.
\end{equation}
Equations~\eqref{eq:Q0}--\eqref{eq:eta} prove Eq.~\eqref{eq:base-poly} for arbitrary complex pair coefficients. Finally the retained perturbation branch gives the exact comparisons
\begin{equation}\label{eq:endpointconstants}
\begin{aligned}
 4000+L_p10^{-10}&=\frac{320000017570043}{80000000000}<4001,\\
 b(10^{-10})&=
 \frac{75804922433633485485467757206438044655485062148689565781001889}
 {76483687031800552982222408550613400134483093405092472000000000}
 >\frac9{10}.
\end{aligned}
\end{equation}
The integer data can be regenerated from the eleven Hamiltonian words and eight coefficients alone. Identity and negative-observable controls, the inadmissible collective jump $J=h$, and the infinite-temperature dephasing control are included in the consumers. They test the intended quantifiers rather than justify any broader theorem.

\section{The cell witness and the local-density argument}\label{app:cell}
\subsection{A cell witness from the polynomial certificate}
The choice $W=p(h)$ requires no additional coefficient list. Polynomial evaluation preserves reality and both global Pauli symmetries. Equations~\eqref{eq:physicalnorm} and~\eqref{eq:eta} imply $\opnorm W<4000$ and
\begin{equation}\label{eq:cell-poly-calibration}
 Q_e^{\tau,W}\succ(1-\eta)\I\succ\frac{999}{1000}\I
 \qquad\text{for all fifteen internal pairs}.
\end{equation}
Thus the finite polynomial certificate supplies the exact norm, symmetry, and drift inputs used in Section~\ref{sec:cells}. The argument does not assert that the embedded $W_v$ commutes with the interacting Gibbs state. Its cancellation against two-body coherent terms follows instead from Eq.~\eqref{eq:twirl}.

An independently constructed dyadic observable with 543 Pauli coefficients also satisfies these inputs. Its original coefficient list and exact consumers are preserved under \texttt{science/DRE12/}, but are not a dependency of the present proof of Theorem~\ref{thm:cells}. The temperature-calibration map of Appendix~\ref{app:temperature} still uses the 543-dimensional observable space and its separate rank certificate.

\subsection{The dimension-free Gibbs cut}
For Hermitian $K,V$ in any finite dimension and fixed real $\beta$, use the normalized derivative~\eqref{eq:duhamel} with a factor $\beta$. Schatten H\"older gives, for $0<u<1$,
\begin{equation}\label{eq:holder}
 \trnorm{\rho^{1-u}V\rho^u}
 \le \norm{\rho^{1-u}}_{1/(1-u)}\opnorm V\norm{\rho^u}_{1/u}
 =\opnorm V.
\end{equation}
The endpoint cases follow by continuity, and $|\Tr\rho V|\le\opnorm V$. Integration proves
\begin{equation}\label{eq:gibbs-dimensionfree}
 \trnorm{\rho_{\beta,K+V}-\rho_{\beta,K}}\le2|\beta|\opnorm V.
\end{equation}
Deleting incident bridges costs at most $s_v$, so Eq.~\eqref{eq:cut} follows at $\beta=1$ independently of $m$.

\subsection{Partial trace of an entire crossing dissipator}
At a cell cut, write the state as $\tau_A\otimes\omega_B$, where the exterior port marginal is $\I_2/2$. For
$J=\sum_b K_b\otimes\sigma_b$,
$\Tr(\sigma_b\omega_{\rm port}\sigma_{b'})=\delta_{bb'}$ and
$\Tr(\sigma_b\sigma_{b'}\omega_{\rm port})=\delta_{bb'}$ give
\begin{equation}\label{eq:crossing}
 \Tr_B\Diss[J](\tau_A\otimes\omega_B)
     =\sum_{b=0}^3\Diss[K_b](\tau_A).
\end{equation}
This remains valid when $\omega_B$ is correlated internally; only its port marginal enters. Scalar removal in the $K_b$ adds one-site coherent terms, whose pairing vanishes. Equation~\eqref{eq:allocation} follows directly from the remaining Pauli coefficients. More explicitly,
\begin{equation}\label{eq:weightidentity}
 \alpha_v+\alpha_u
 =\sum_{(a,b)\ne(0,0)}|j_{ab}|^2
       +\sum_{a\ne0,b\ne0}|j_{ab}|^2\ge\gamma.
\end{equation}
The saved exact interface check enumerates 1800 complex matrix identities for this reduction and separately checks the scalar gauge. The analytic tensor argument is Eq.~\eqref{eq:crossing}, not an extrapolation from enumeration.

If a jump does not touch cell $v$, trace preservation makes its pairing with $W_v$ zero even at a correlated target. If it touches $v$, the cut error is bounded by
$\opnorm W\,8\gamma\,2s_v\le64000s\gamma$.
At most two cells are touched, so summing yields $128000s\Gamma$. Internal jumps have rate allocation exactly $\gamma$; crossing jumps satisfy Eq.~\eqref{eq:weightidentity}. These facts, followed by the exact coherent cancellation, prove Theorem~\ref{thm:cells} without a hidden activity bound or a restriction to graph-neighbor baths.

\subsection{Why the output is normalized by volume}
For a full-rank cell state $\tau$ and Hermitian $X$ with $\Tr X=0$, set
$\rho=\tau^{\otimes m}$ and
$Y=\sum_v\tau^{\otimes(v-1)}\otimes X\otimes\tau^{\otimes(m-v)}$.
The inequality $\trnorm Y\le\|\rho^{1/2}\|_2\|\rho^{-1/2}Y\|_2$ gives
\begin{equation}\label{eq:volumeproof}
 \trnorm Y^2\le\Tr(Y\rho^{-1}Y)=m\Tr(X\tau^{-1}X).
\end{equation}
Cross terms vanish because $\Tr X=0$. Taking a fixed nonzero local dissipator on every cell makes $Y$ the full output and gives total noise rate $m\gamma$. The ratio to total noise is then $O(m^{-1/2})$. This retained boundary example explains the local-density normalization; it does not weaken the positive local-output bound.

\section{Exact calibration and the high-temperature open family}\label{app:temperature}
\subsection{The 468-coordinate map}
Let $\mathcal O$ be the real vector space of Hermitian six-qubit observables invariant under both global Pauli conjugations and real in the computational basis. A Pauli count gives dimension 544, or 543 after deleting identity. For $E_\beta=e^{-\beta h}$ define the linear Gram map using the normalized trace
\begin{equation}\label{eq:Mdefinition}
 F_{e,ab}^{\beta}(O)=\frac1{64}\Tr\left[E_\beta
    \left(P_aOP_b-\tfrac12\{P_aP_b,O\}\right)\right].
\end{equation}
This factor $1/64$ is material: $z_\beta=\Tr E_\beta/64$ and the physical Gram is $F_e^\beta/z_\beta$.

On each pair the four character blocks have sizes $3,4,4,4$. For the rank certificate use $D_{aa}=i^{\epsilon_a}$ with $\epsilon_a=n_Y(P_a)\bmod2$; $D^\dagger F_e^\beta D$ is real symmetric within each block. This phase convention differs from Appendix~\ref{app:polynomial} by a real diagonal sign and does not change calibration to identity. Each pair has $3\cdot4/2+3(4\cdot5/2)=36$ independent real entries. Across fifteen pairs the only repetitions are eighteen one-site diagonals, each occurring five times. There are therefore
\begin{equation}\label{eq:468}
 15\cdot36-18(5-1)=468
\end{equation}
independent real coordinates: 153 diagonal, 135 real off-diagonal, and 180 imaginary off-diagonal coordinates before phase adjustment. Each off-diagonal coordinate has union of supports equal to its specified pair. This is a symmetry-reduced noise-calibration space, not the entire signed stationary-superoperator space.

Let $M(\beta)$ be the resulting $468\times543$ real linear map. The supplied data select a fixed ordered set of 468 observable columns. For its square restriction $M_*(1)$, a dyadic proposed inverse $B$ is certified by exact degree-80 Taylor arithmetic and tail estimates to satisfy
\begin{equation}\label{eq:inverse-rank}
 \|\I-BM_*(1)\|_\infty<3\cdot10^{-9}<1.
\end{equation}
Here the matrix norm is the maximum absolute row sum. A Neumann-series argument proves invertibility; a floating-point rank decision is not used. The independent consumer checks all $468^2=219024$ selected entries and the complete inverse residual. The selected columns, coordinate conventions, inverse integers, and rational error allowance are in
\texttt{science/DRE12/results/symmetry\_reduced\_rank\_certificate.json.gz}.

\subsection{Algebraic-temperature transfer}
All entries of $h$ are algebraic. Its distinct eigenvalues $E_j$ and spectral projectors are algebraic, since $h$ is Hermitian and the projectors are polynomials in $h$ with algebraic coefficients. Thus
\begin{equation}\label{eq:exppoly}
 \det M_*(\beta)=\sum_\ell a_\ell e^{-\beta\lambda_\ell},
 \qquad a_\ell,\lambda_\ell\text{ algebraic},
\end{equation}
after \emph{first grouping equal sums of energies}. The certified nonzero value at one implies that at least one grouped coefficient is nonzero. For nonzero real algebraic $\beta$, the distinct $-\beta\lambda_\ell$ are algebraic and distinct. The classical Lindemann--Weierstrass linear-independence statement makes Eq.~\eqref{eq:exppoly} nonzero.

Let $n$ be the independent-coordinate vector that is one on diagonals and zero on off-diagonals. Set the selected coefficients to
\begin{equation}\label{eq:solve-beta}
 w_*(\beta)=M_*(\beta)^{-1}z_\beta n,
\end{equation}
and all other coefficients to zero. This defines $O_\beta$ and $C_\beta$ in Eqs.~\eqref{eq:calibration}--\eqref{eq:Cbeta}. Repeated one-site diagonals agree, and reversing the phase adjustment leaves identity, so every full complex pair Gram is exactly $\I_{15}$. This proves Proposition~\ref{prop:calibration}. The determinant is a nonzero real-analytic function of $\beta$, so its real zeros are locally discrete. At $\beta=0$, nonzero Pauli dephasing fixes the maximally mixed state; neither calibration nor an obstruction is asserted there.

This is a standard arithmetic nonvanishing argument applied to a specified certified minor. It gives no favorable upper bound on $C_\beta$ as $\beta$ approaches zero. In particular it cannot transfer the norm $4000$ or the numerical bridge budget from inverse temperature one.

\subsection{Removing target symmetry in one cell}
Let $P_*=\pauli{ZZIIII}$ and let $\mathcal U\subset\Vtwo$ be the 152-dimensional coefficient hyperplane omitting $P_*$. The exact Gram matrix $B_h$ of $K\mapsto i[h,K]$ on $\mathcal U$ has a rational inverse with
\begin{equation}\label{eq:commutator-inverse}
 \|B_h^{-1}\|_\infty=\frac{921920}{167421}<6.
\end{equation}
It follows that $\hsnorm{i[h,K]}>\hsnorm K/\sqrt6$ for nonzero $K\in\mathcal U$ and that the two-body commutant of $h$ is precisely $\R h$. This finite certificate is supplied separately from the temperature-rank certificate.

Use real Hilbert spaces of Hermitian matrices with inner product $\Tr(AB)/64$, and define
\begin{equation}\label{eq:AH}
 A_HK=i[K,64\rho_{\beta,H}],\qquad K\in\mathcal U.
\end{equation}
The factor $64$ must not be dropped. Divided differences in an eigenbasis of $h$, $\opnorm h\le11$, and $z_\beta\le e^{11|\beta|}$ give, for $K\ne0$,
\begin{equation}\label{eq:betagap}
 \hsnorm{A_hK}\ge |\beta|e^{-22|\beta|}\hsnorm{i[K,h]}
                  >a_\beta\hsnorm K.
\end{equation}
The operator version of the normalized derivative gives
$\opnorm{\rho_{\beta,H}-\rho_{\beta,h}}\le2|\beta|\epsilon$.
Consequently $\|A_H-A_h\|\le256|\beta|\epsilon$ for $\epsilon=\opnorm V$, where this is the induced normalized-Hilbert--Schmidt norm.

For $\epsilon\le r_\beta$ from Eq.~\eqref{eq:rbeta}, $A_H^*A_H$ is invertible. Define the orthogonal projection and adapted observable
\begin{equation}\label{eq:projection}
 \Pi_H=A_H(A_H^*A_H)^{-1}A_H^*,\qquad
 \widetilde O_H=(\I-\Pi_H)O_\beta.
\end{equation}
At the reference point, $A_h^*O_\beta=0$ by real/global-Pauli symmetry. For completeness, let $\delta=\|A_H-A_h\|\le256|\beta|\epsilon$. The radius in Eq.~\eqref{eq:rbeta} gives $\delta\le a_\beta/2$, so the least singular value of $A_H$ exceeds $a_\beta-\delta$. For $y=A_HK$, orthogonality at the reference point gives
\[
 |\langle O_\beta,y\rangle|
 =|\langle O_\beta,(A_H-A_h)K\rangle|
 \le\frac{\delta}{a_\beta-\delta}\hsnorm{O_\beta}\hsnorm y.
\]
Taking the supremum over unit vectors in the range of $A_H$ proves
$\hsnorm{\Pi_H O_\beta}\le2\delta C_\beta/a_\beta$.
The dimension-64 inequality $\opnorm X\le8\hsnorm X$ now yields
\begin{equation}\label{eq:projection-bound}
 \opnorm{\Pi_HO_\beta}
 \le\frac{4096C_\beta|\beta|\epsilon}{a_\beta}\le\frac1{32}.
\end{equation}
In particular $\opnorm{\widetilde O_H}<C_\beta+1$.

Every two-body coherent $G$, after removing its scalar, decomposes as $G=aH+K$ with $K\in\mathcal U$, since the $P_*$ coefficient of $H$ has magnitude at least $1-\epsilon\ge1/2$. The $aH$ part commutes with the target and the $K$ part pairs to zero by Eq.~\eqref{eq:projection}. This decomposition uses the \emph{current} $H$, not $h$, and avoids a loss proportional to unrestricted coherent strength.

At the reference point each pair jump has pairing exactly $\gamma$. The change of observable costs at most $8\gamma/32=\gamma/4$. By Eq.~\eqref{eq:gibbs-dimensionfree}, the state change costs at most
$16C_\beta|\beta|\epsilon\gamma\le\gamma/4$.
Thus the adapted pairing is at least $\gamma/2$; summation proves the claimed drift. Finally, for the full two-body Hamiltonian space, a pair Pauli term overlaps nine pair supports with nine choices each and six one-site terms, giving maximum degree $9\cdot9+6-1=86$. A one-site term has degree 47. These counts justify the normalized application of the separability theorem in Corollary~\ref{cor:sep-ball}.

\section{Reproducibility and certificate boundaries}\label{app:repro}
The inverse-temperature-one results use the same inputs: eleven Hamiltonian Pauli words and eight integer polynomial coefficients. Theorem~\ref{thm:finite} additionally specifies the perturbation class and radius; Theorem~\ref{thm:cells} uses the analytic symmetry and local-cut arguments. Temperature calibration requires a separate selected square minor and its dyadic inverse certificate; the symmetry-breaking high-temperature family additionally requires the commutator inverse. Neither inverse-temperature-one theorem depends on the larger rank calculation.

The accompanying package preserves the original native scientific trees under \texttt{science/}, accepted formal evidence under \texttt{verification/}, and fresh replay receipts under \texttt{review\_checks/}. The submitted manuscript and historical support records are preserved under \texttt{provenance/}. The full unchanged cumulative ZIP and its recorded hash are retained under \texttt{provenance/}. The scientific source files have not been rewritten to match the revised exposition. The claim map is \texttt{support/CLAIM\_SOURCE\_MAP.md}; the comparison-paper index is \texttt{review/SOURCE\_VERSION\_INDEX.md}.

The full polynomial replay uses three arithmetic routes: standard-library block reconstruction, an independent Pauli implementation, and literal trace/LDL calculations. These check all sixty pair blocks, 225 leading minors, and scalar constants. The sector replay separately reconstructs the scaled polynomial, all four physical sector actions, the complete frame, and the integer norm row bounds. The retained cell and rank consumers reconstruct all fifteen complex Gram matrices, the selected 468-coordinate inverse residual, and the crossing/scalar-gauge interfaces. The commutator consumer verifies the exact rational inverse on the 152-dimensional complement. Successful execution establishes these finite checks; the infinite-parameter extensions are the written analytic arguments.

The final accepted source companion under \texttt{verification/FINAL\_DRE15\_41/} supplies exactly 41 current sources: six copied dependencies and 35 new DRE15 modules. Its completed zero-reuse cold reports 227 standard-only axiom prints, 246 stable pins and all 41 source/object pairs preserved; fresh joined and terminal review gave a qualified pass for the physical witness norm at most 3999. Historical eight-module evidence and the DRE13/DRE14 snapshots remain distinct, with copied dependencies counted once. No publication-side Lean recompilation was performed.

The historical DRE13 reference closure separately includes the actual normalized Gibbs derivative and continuity. Those old accepted declarations are not new DRE15 work and do not substitute an old witness for the new polynomial source. The full physical norm chain is now accepted; the new-source pair-Gram positivity, thermal transfer/drift and complete stationarity assemblies remain outside the current endpoint. The exact source/receipt map is \texttt{support/CURRENT\_LEAN\_SCOPE.md}. Larger formal extensions are not pending promises in this release.

The polynomial observable $W=p(h)$ satisfies the norm, complex-Gram, and symmetry hypotheses of the cell argument, so the many-cell proof uses it in place of the separate dyadic observable. The independent dyadic witness and its checks are retained in the evidence package.



\begin{thebibliography}{99}

\bibitem{Bairey2020} Eyal Bairey, Chu Guo, Dario Poletti, Netanel H. Lindner, and Itai Arad. Learning the dynamics of open quantum systems from their steady states. New Journal of Physics 22, 032001 (2020). \href{https://doi.org/10.1088/1367-2630/ab73cd}{[doi]} \href{https://arxiv.org/abs/1907.11154v3}{[arXiv:1907.11154v3]}.

\bibitem{SouzaIemini} Leonardo da Silva Souza and Fernando Iemini. Lindbladian reverse engineering for general non-equilibrium steady states: A scalable null-space approach. SciPost Physics 20, 009 (2026). \href{https://doi.org/10.21468/SciPostPhys.20.1.009}{[doi]} \href{https://arxiv.org/abs/2408.05302v2}{[arXiv:2408.05302v2]}.

\bibitem{Guo2025} Jinkang Guo, Oliver Hart, Chi-Fang Chen, Aaron J. Friedman, and Andrew Lucas. Designing open quantum systems with known steady states: Davies generators and beyond. Quantum 9, 1612 (2025). \href{https://doi.org/10.22331/q-2025-01-28-1612}{[doi]} \href{https://arxiv.org/abs/2404.14538v2}{[arXiv:2404.14538v2]}.

\bibitem{Kastoryano2016} Michael J. Kastoryano and Fernando G. S. L. Brand\~ao. Quantum Gibbs samplers: the commuting case. Communications in Mathematical Physics 344, 915--957 (2016). \href{https://doi.org/10.1007/s00220-016-2641-8}{[doi]} \href{https://arxiv.org/abs/1409.3435v3}{[arXiv:1409.3435v3]}.

\bibitem{Tupkary2023} Devashish Tupkary, Abhishek Dhar, Manas Kulkarni, and Archak Purkayastha. Searching for Lindbladians obeying local conservation laws and showing thermalization. Physical Review A 107, 062216 (2023). \href{https://doi.org/10.1103/PhysRevA.107.062216}{[doi]} \href{https://arxiv.org/abs/2301.02146v2}{[arXiv:2301.02146v2]}.

\bibitem{Sarma2026} Soumyadeep Sarma, Manas Kulkarni, Archak Purkayastha, and Devashish Tupkary. Semidefinite programming for understanding the limitations of Lindblad equations. Physical Review A 114, 012423 (2026). \href{https://doi.org/10.1103/jyck-mvlg}{[doi]} \href{https://arxiv.org/abs/2602.01794v2}{[arXiv:2602.01794v2]}.

\bibitem{Linowski2023} Tomasz Linowski, {\L}ukasz Rudnicki, and Clemens Gneiting. Spectral stabilizability. Physical Review A 107, 042218 (2023). \href{https://doi.org/10.1103/PhysRevA.107.042218}{[doi]} \href{https://arxiv.org/abs/2212.12245v2}{[arXiv:2212.12245v2]}.

\bibitem{Carlen2024} Eric A. Carlen, David A. Huse, and Joel L. Lebowitz. Stationary states of boundary driven quantum systems: some exact results. Physical Review A 111, 012210 (2025). \href{https://doi.org/10.1103/PhysRevA.111.012210}{[doi]} \href{https://arxiv.org/abs/2408.06887v2}{[arXiv:2408.06887v2]}.

\bibitem{Johnson2016} Peter D. Johnson, Francesco Ticozzi, and Lorenza Viola. General fixed points of quasi-local frustration-free quantum semigroups: from invariance to stabilization. Quantum Information and Computation 16, 657--699 (2016). \href{https://doi.org/10.26421/QIC16.7-8-5}{[doi]} \href{https://arxiv.org/abs/1506.07756v2}{[arXiv:1506.07756v2]}.

\bibitem{Liu2025} Yuhan Liu, Alberto Ruiz-de-Alarc\'{o}n, Georgios Styliaris, Xiao-Qi Sun, David P\'{e}rez-Garc\'{i}a, and J. Ignacio Cirac. Parent Lindbladians for Matrix Product Density Operators. Physical Review Research 8, 013210 (2026). \href{https://doi.org/10.1103/1qyd-59z7}{[doi]} \href{https://arxiv.org/abs/2501.10552v2}{[arXiv:2501.10552v2]}.

\bibitem{Bakshi2025} Ainesh Bakshi, Allen Liu, Ankur Moitra, and Ewin Tang. High-Temperature Gibbs States are Unentangled and Efficiently Preparable. arXiv:2403.16850v2 (2025). \href{https://arxiv.org/abs/2403.16850v2}{[arXiv:2403.16850v2]}.

\bibitem{Chen2025} Chi-Fang Chen, Michael J. Kastoryano, and Andr\'{a}s Gily\'{e}n. An efficient and exact noncommutative quantum Gibbs sampler. arXiv:2311.09207v2 (2025). \href{https://arxiv.org/abs/2311.09207v2}{[arXiv:2311.09207v2]}.

\bibitem{Ding2024} Zhiyan Ding, Bowen Li, and Lin Lin. Efficient quantum Gibbs samplers with Kubo--Martin--Schwinger detailed balance condition. Communications in Mathematical Physics 406, 67 (2025). \href{https://doi.org/10.1007/s00220-025-05235-3}{[doi]} \href{https://arxiv.org/abs/2404.05998v5}{[arXiv:2404.05998v5]}.

\bibitem{Bertoni2026} Nicola Bertoni and Giacomo De Palma. Rapid mixing for Gibbs samplers for quantum spin systems with all-to-all interactions. arXiv:2610.40361v1 (2026). \href{https://arxiv.org/abs/2610.40361v1}{[arXiv:2610.40361v1]}.

\bibitem{Bergamaschi2026} Thiago Bergamaschi. The stationarity test: a framework for learning quantum many-body systems from their thermal states. arXiv:2610.01074v1 (2026). \href{https://arxiv.org/abs/2610.01074v1}{[arXiv:2610.01074v1]}.

\bibitem{Ma2026} Ruochen Ma, Vedika Khemani, and Shengqi Sang. Circuit-based characterization of finite-temperature quantum phases and self-correcting quantum memory. arXiv:2509.15204v3 (2026). \href{https://arxiv.org/abs/2509.15204v3}{[arXiv:2509.15204v3]}.

\bibitem{Lean4} Leonardo de Moura and Sebastian Ullrich. The Lean 4 Theorem Prover and Programming Language. Automated Deduction -- CADE 28, 625--635 (2021). \href{https://doi.org/10.1007/978-3-030-79876-5_37}{[doi]}.

\bibitem{Mathlib} {The mathlib Community}. The Lean Mathematical Library. Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs, 367--381 (2020). \href{https://doi.org/10.1145/3372885.3373824}{[doi]} \href{https://arxiv.org/abs/1910.09336v2}{[arXiv:1910.09336v2]}.

\bibitem{Gatermann2004} Karin Gatermann and Pablo A. Parrilo. Symmetry groups, semidefinite programs, and sums of squares. Journal of Pure and Applied Algebra 192, 95--128 (2004). \href{https://arxiv.org/abs/math/0211450v1}{[arXiv:math/0211450v1]}.

\end{thebibliography}
\end{document}